\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\ord}{ord}

\title{Jordan types of resonant parabolic complete intersections}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{21 December 2026}
\begin{document}
\begin{abstract}
Let a finite local complete intersection in two variables over a characteristic-zero field be preserved by the derivation \(u^2\partial_u\). The action on the annihilator of the fixed parameter \(x\) defines a linear coefficient \(r\). We show that every drop of size at least two in the \(x\)-adic layer lengths determines \(r\), so there is at most one such drop. When \(r=\dim_k A/xA=E\ge2\), we classify the Jordan types of multiplication by \(x\): their parts in increasing order are \(w,w+2t,\ldots,w+(2E-2)t\), with \(1\le w\le\max(t,2t-2)\). A finite system of Hankel moments gives all corresponding ideals in the fixed coordinates and yields examples over \(\mathbf Q\).
\end{abstract}
\maketitle
\tableofcontents

\section{The coefficient on the annihilator}

Let \(k\) be a field of characteristic zero, \(R=k[[x]]\), and
\(A=R[[u]]/I\) a nonzero finite local complete intersection.
Suppose \(I\) is stable under \(\delta=u^2\partial_u\). Write
\(E=\dim_k A/xA\) and suppose \(E\ge2\). Put \(L=(0:_A x)\).
A socle functional, that is, a linear functional
\(\lambda:A\to k\) nonzero on the socle, gives a perfect multiplication pairing.
It identifies \(L\) with the dual of \(A/xA=k[u]/(u^E)\);
in particular \(L\) is free of rank one over \(k[u]/(u^E)\).
For a generator \(G\) define \(r\in k\) by
\[
                       \delta G=(ru\bmod u^2)G .
\]
The constant term is zero since \(\delta\) is nilpotent on \(A\)
and hence on \(L/uL\). The coefficient \(r\) is independent of \(G\):
changing generators by a unit adds its logarithmic derivative, which
is divisible by \(u^2\). We call \(r=E\) the resonant case.

The Jordan type studied here is for multiplication by the fixed
coordinate \(x\), not the derivation. Altafi, Iarrobino and Khatami
\cite{AIK} classify Jordan types for linear forms in homogeneous height-two
complete intersections in terms of Hilbert functions and higher Hessians.
Our classification is for local algebras with a specified parabolic
derivation and a constraint on its action on \(L\). No grading or
algebraic closure of \(k\) is required. The cut calculations of
\cite{punctured,overlap} give different criteria: they neither impose this
resonance nor determine this Jordan type.

\begin{proposition}\label{drop}
Let \(e_i=\dim_k x^iA/x^{i+1}A\), including the final drop to zero.
If \(e_i-e_{i+1}\ge2\), then \(E+r=e_i+e_{i+1}\).
In particular, at most one drop has size at least two.
\end{proposition}
\begin{proof}
Write \(L_i=L\cap x^iA\). Multiplication by \(x\) on \(x^iA\)
shows \(\dim_k L_i=e_i\), hence \(L_i=u^{E-e_i}L\).
The injection \(L_i/L_{i+1}\to x^iA/x^{i+1}A\) is equivariant for
\(\delta\), and its image is the unique \(k[u]\)-submodule of its
length in \((k[u]/u^{e_i})x^i\), namely the one generated by
\(u^{e_{i+1}}x^i\).
The first-order coefficient of \(\delta\) on a generator of the
source is \(E-e_i+r\) and on a generator of the image is \(e_{i+1}\).
These coefficients are visible when the common length is at least two.
The sums \(e_i+e_{i+1}\) strictly decrease between strict drops.
\end{proof}

\section{The classification}
Use the \(R\)-module \(P=k((x))/R\). A sequence \(M_j\in P\) with
bounded pole order in \(x\), eventually zero in \(j\), defines an
\(R\)-linear map \(M:R[[u]]\to P\) by \(M(u^j)=M_j\).
Its product radical is \(\{a:M(ab)=0\text{ for every }b\}\).
Equivalently this is the product radical of the scalar functional
\([x^{-1}]M\), since one can test against every \(x^ib\).
Empty products below equal one.

\begin{theorem}\label{classification}
In the resonant case the block lengths of \(x\), listed in increasing
order, are exactly
\[
   w,\ w+2t,\ \ldots,\ w+(2E-2)t,\qquad
   t\ge1,\quad 1\le w\le \max(t,2t-2).
\]
More precisely, put \(D=2E-2\). All the ideals in the fixed coordinates
are product radicals of the following moments. Choose \(z\in R\) of
order \(t\), \(b\in D+xR\), and \(p\in xR\) satisfying
\[
                 (b-D)p\equiv z,\qquad p^2\equiv0
                         \pmod{x^w}.
\]
Put \(N=w+Dt\), \(c_0=1\), and \(c_{j+1}=c_j/(b-j)\) for \(0\le j<D\).
Set
\[
 M_j=x^{-N}z^j c_j\quad(0\le j\le D),\qquad
 M_{D+1}=pM_D,\qquad M_j=0\quad(j>D+1)
\]
in \(P\). The parameters need not be unique.
\end{theorem}

\subsection{The recurrence and the nondegenerate minors}

For any socle functional define \(h\in A\) by
\(\lambda(\delta a)=\lambda(ha)\) for all \(a\in A\), using
perfection. Its constant term is zero by testing on the socle,
which is a one-dimensional stable subspace with nilpotent action.
Testing on \(u^{E-2}G\), whose product with \(u\) is a socle
generator, shows that the coefficient of \(u\) in \(h|_{x=0}\)
is \(E-2+r\). Here \(h|_{x=0}\) only needs to be interpreted
modulo \(u^E\).
Replacing \(\lambda\) by \(a\mapsto\lambda(\exp(g)a)\) changes
\(h\) to \(h-\delta g\). In a formal lift every term divisible by
\(u^2\) is in the image of \(u^2\partial_u\) on \(uR[[u]]\).
Thus when \(r=E\) we may take \(h=bu-z\) with \(b(0)=D\) and
\(z\in xR\).

Let \(N\) be the nilpotence index of \(x\).
Proposition \ref{drop} implies that the last nonzero layer has
dimension one and is generated by \(x^{N-1}\), which spans the
socle. Define
\[
              M_j=\sum_{i\ge0}\lambda(x^iu^j)x^{-i-1}.
\]
Rescaling the functional by an \(R\)-unit arranges \(M_0=x^{-N}\)
in \(P\) and leaves \(h\) unchanged. The defining equation of \(h\)
gives
\[
                     (b-j)M_{j+1}=zM_j .
                     \tag{R}\label{rec}
\]
This determines the moments through \(D\).

Use \(1,u,\ldots,u^{E-1}\) as \(R\)-generators of \(A\).
Their Hankel matrix, with entries lifted to \(k((x))\), is
\[
 H=x^{-N}Z C Z,\qquad Z=\operatorname{diag}(1,z,\ldots,z^{E-1}),
 \qquad C=(c_{i+j})_{0\le i,j<E}.
\]
For \(0\le a<E\), the leading principal determinant of size \(a+1\)
of \(C\) is
\[
       \left(\prod_{j=1}^{a}j!\right)\prod_{i=0}^{a}c_{i+a}.
\]
Indeed factor \(c_{i+a}\) out of row \(i\). Column \(j\) now
evaluates the polynomial \(\prod_{\ell=j}^{a-1}(b-i-\ell)\)
at \(i=0,\ldots,a\). Reversing the columns makes the degrees
increasing, and the leading signs cancel the reversal sign,
leaving the Vandermonde product. Thus every pivot is a unit.
If \(z=0\), perfection and the displayed Gram matrix give only
one generator modulo \(x\), contrary to \(E\ge2\).
For \(t=\ord_x z\), symmetric elimination of \(C\) yields an
integral congruence diagonalization of \(H\) with entries
\(x^{-N}z^{2i}\) times units: the subdiagonal elimination
coefficients acquire a factor \(z^{i-j}\) at \((i,j)\), \(i>j\).
The product radical on the generator module is the kernel of \(H\)
modulo \(R^E\). As exactly \(E\) cyclic summands survive, we obtain
\(w=N-Dt>0\) and the displayed block lengths.

\subsection{The terminal moment}

Write \(u^E=\sum_{i<E}q_i u^i\) with \(q_i\in xR\), using
\(A/xA=k[u]/u^E\). From elimination there is a monic polynomial
\(B\) of degree \(E-1\) orthogonal to lower powers for the lift \(H\).
Its coefficient in degree \(i<E-1\) is divisible by \(z^{E-1-i}\).
Thus \(M(Bu^E)=q_{E-1}M(B^2)\in xM_D R\). The lower terms of
\(B\) contribute elements of \(zM_D R\), by the formulas through
\(D\). We conclude \(M_{D+1}=pM_D\) for \(p\in xR\).
Equation \eqref{rec} at \(j=D\) now gives the first congruence of
Theorem \ref{classification}.

Use exact Laurent lifts of these moments. The vector
\(\mathbf v=(M_{E+i})_{0\le i<E}\) is
\(x^{-N} Z z^{E-1}d\), where \(d_i=z c_{E+i}\) for \(i<E-1\)
and \(d_{E-1}=p c_D\). Consequently
\[
  (H^{-1}\mathbf v)_i=z^{E-1-i}(C^{-1}d)_i .
\]
These coefficients represent \(u^E\), by perfection on the
generators. Pairing \(u^E\) with itself and applying \eqref{rec}
at \(j=D+1\) gives
\[
              d^{\mathsf T}C^{-1}d\equiv
                     \frac{c_Dzp}{b-D-1}\pmod{x^w}.
\]
The coefficient of \(p^2\) on the left is a unit, by the
penultimate principal minor. If \(w>t\), the first congruence
forces \(s=\ord_x p<t\). Then \(2s\) is the unique lowest
possible order in this equation, so \(2s\ge w\); in particular
\(w\le2t-2\). If \(w\le t\), every term involving \(z\) vanishes
modulo \(x^w\), so again \(p^2\equiv0\).
In both cases \(z^2,zp,p^2\) vanish modulo \(x^w\). The remaining
moments vanish by \eqref{rec}, because \(b-j\) is a unit for
every \(j>D\).

\subsection{Sufficiency}

Conversely take parameters as in Theorem \ref{classification}.
The congruences imply \((z,p)^2\subseteq(x^w)\), since if \(t<w\)
they give \(2\ord_x p\ge w\) and \(\ord_x p<t\).
It follows that \eqref{rec} holds at every index. The product
rule then proves that the product radical is stable under \(\delta\).

For completeness the first \(E\) powers of \(u\) generate the
resulting quotient. Define \(q=H^{-1}\mathbf v\) by the expression
above; \(q_i\in z^{E-1-i}(z,p)R\). The monic relation
\(F=u^E-\sum_{i<E}q_i u^i\) pairs to zero with
\(1,\ldots,u^{E-1}\) by construction. Pairing with \(u^E\)
gives zero by \((z,p)^2\subseteq(x^w)\) and the same quadratic
expression in \(d\). For \(l\ge1\) the remaining terms
\(q_iM_{E+l+i}\) vanish: if \(E+l+i\le D\) their lifted
\(x\)-factors contain \(x^{-N}z^{D}z^{l+1}(z,p)\);
at \(E+l+i=D+1\) they contain
\(x^{-N}z^{D}z^{l}p(z,p)\); at larger indices the moment
is zero. Hence \(F\) is in the product radical.
The Gram diagonalization gives exactly the claimed strings
and \(A/xA=k[u]/u^E\).
The quotient is finite local and Gorenstein by the nondegenerate
scalar multiplication pairing. A height-two Gorenstein ideal in
the regular local ring \(k[[x,u]]\) is generated by a regular
sequence: in the minimal length-two free resolution the last
rank is the type, hence one, and the middle rank is two.
Finally the recurrence gives the adjoint coefficient \(b(0)=D\);
testing again on \(u^{E-2}G\) gives \(r=E\).

The allowed range is attained over every characteristic-zero
field. Take \(z=x^t\). If \(w\le t\), take \(p=0,b=D\).
If \(t<w\le2t-2\), take \(p=x^{\lceil w/2\rceil}\) and
\(b=D+x^{t-\lceil w/2\rceil}\).

\section{Half-length ideals and examples}

\begin{proposition}
If \(w\) is even, the algebra of Theorem \ref{classification}
has a \(\delta\)-stable square-zero ideal of half its length.
If \(w\) is odd and \(k\) admits an ordering, there is no
square-zero ideal of half its length.
\end{proposition}
\begin{proof}
The ideal
\[
                      \sum_{j\ge1}(x^j A\cap (0:_A x^j))
\]
is stable. It squares to zero since for two summands the
larger power of \(x\) kills the element annihilated by the
smaller one. On an \(x\)-block of length \(m\) it occupies
the last \(\lfloor m/2\rfloor\) places, proving the even case.

In the odd case consider the scalar form \([x^{-1}]M(ab)\)
and its orthogonal decomposition into the blocks obtained by
Gram elimination. On an odd block of length \(m\), the last
\((m-1)/2\) places form a totally isotropic subspace. Its
orthogonal quotient is a line with coefficient the leading
unit of the diagonal \(P\)-valued entry. These coefficients
are positive in any ordering: at \(x=0\) all \(c_j\) are
positive rational numbers, the pivot is a quotient of two
positive leading minors, and the leading factor of \(z^{2i}\)
is a square. Thus the whole form has an orthogonal
decomposition into hyperbolic planes and an \(E\)-dimensional
positive definite part. A totally isotropic space projects
injectively onto the negative summand after diagonalizing
the hyperbolic planes, so its dimension is at most
\((\dim_k A-E)/2\). A square-zero ideal is totally isotropic.
\end{proof}

\begin{example}
At \(t=3,w=4\), the nonzero terminal moment for
\(z=x^3,p=x^2,b=D+x\) gives lengths \(4,10,\ldots,4+6(E-1)\)
over \(\mathbf Q\), with a stable square-zero ideal of half length.
In height two, the pairs \((1,3)\), \((2,6)\) and \((4,10)\)
occur, but \((3,7)\) does not: its spacing forces \(t=2\), for
which \(w\le2\). The restriction is stronger than merely having
unit drops at the strict \(x\)-adic layer transitions.
\end{example}

\begin{example}
The resonance assumption is genuine. For every \(E\ge3\), set
\[
  G=\sum_{i=0}^{E-1}\frac{x^i u^{E-1-i}}{i!},\qquad
  F=uG+x^E/E!,\qquad I=(xG,F).
\]
The homogeneous forms \(xG,F\) of degree \(E\) have no common
factor, so the length is \(E^2\). Direct differentiation gives
\(\delta G=(-u-x)G+EF\) and
\(\delta F=EuF-u(xG)\). Multiplication by \(x\) identifies
\(xA\) with \(k[[x,u]]/(G,x^E)\), since \(x\) is regular
modulo \(F\). This last quotient is free of rank \(E-1\) over
\(k[x]/x^E\) by the monic relation \(G=0\).
Also \(L\) is generated by the class of \(G\), giving \(r=-1\).
Thus the layer heights are \(E\) followed by \(E\) copies of
\(E-1\), then zero, illustrating Proposition \ref{drop}.
\end{example}

\section*{Scope and provenance}
The resonance equation is an assumption on the reduced algebra.
The arguments prove neither that a pair of arithmetic comparisons
forces resonance nor that the listed algebras arise in a common
ambient comparison. ChatGPT assisted with drafting, proof review
and comparison with prior work. No proof relies on code.


\begin{thebibliography}{9}
\bibitem{AIK} N. Altafi, A. Iarrobino and L. Khatami,
\emph{Complete intersection Jordan types in height two},
J. Algebra \textbf{557} (2020), 224--277.
\href{https://arxiv.org/abs/1810.00716}{arXiv:1810.00716}.
\bibitem{punctured} L. Duchet-Annez,
\emph{Semilinear rigidity on punctured cuts},
\href{https://hexagonmath.org/2612.05463v1}{Hexagon 2612.05463v1}, 2026.
\bibitem{overlap} L. Duchet-Annez,
\emph{Sharp overlap bounds for doubled Artinian cuts},
\href{https://hexagonmath.org/2612.05462v1}{Hexagon 2612.05462v1}, 2026.
\end{thebibliography}
\end{document}